\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}

\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newcommand{\proofat}[1]{\hfil\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}}

\title[Split three-point Campana conditions]{Dessins and finiteness for split three-point Campana conditions}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\dedicatory{Research manuscript}
\date{December 23, 2026}
\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Dessins and finiteness for split three-point Campana conditions},pdfsubject={Number theory and arithmetic geometry}}

\allowdisplaybreaks[2]
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}

\begin{document}
\begin{abstract}
Let $L$ be the rational field or a fixed imaginary quadratic field.
On the projective line over $L$, prescribe weak Campana multiplicities
$2,k,\ell$ at three distinct $L$-rational points, with
$1/k+1/\ell<1/2$. From the spectral height inequality of OpenAI for
nonrational marks we deduce finiteness outside any fixed finite
set of omitted places. We derive the uniform constant and local
bounds for each algebraic mark and handle rational marks separately. Four dessins supply a pair of covers
for each minimal signature, $(2,4,5)$ and $(2,3,7)$. Choosing the
orientation of a cover controls the larger of the numerator and
denominator over the rationals. In bounded degree we quantify the
loss when different embeddings require opposite choices. That loss
vanishes over the two types of fields above. The same estimate permits moving exceptional primes of sublinear total logarithmic weight under a uniform margin at infinity.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
All logarithms are natural unless a base is given. Write
$t_+=\max(t,0)$ and $\log^+ t=(\log t)_+$ for $t>0$.
For a point $x\ne0,1,\infty$ on the projective line the contact
orders with $0,1,\infty$ at a finite place $v$ are
\[
 \max\{v(x),0\},\qquad \max\{v(1-x),0\},\qquad \max\{-v(x),0\},
\]
where $v$ has value group $\mathbb Z$. The weak Campana condition
requires each positive order to reach its prescribed threshold
outside a fixed finite set of places. For instance, order five is
allowed at a marking of multiplicity four, even though four does
not divide five. For arbitrary split markings take the order
of the determinant of the two locally primitive coordinate rows.
Multiplication of either row by a unit leaves this order unchanged.

We distinguish the integral order $v$ from $\nu_v=v/v(p)$ at
$v\mid p$. For a field $L$ put $n_v=[L_v:\Q_p]/[L:\Q]$ and
$|z|_v=p^{-\nu_v(z)}$. Our absolute logarithmic height is
\[
 h(x)=\frac{1}{[L:\Q]}\sum_{\sigma:L\hookrightarrow\C}
 \log^+|\sigma x|+\sum_{p,v\mid p}n_v\log^+|x|_v.
\]
The product formula gives $h(1/x)=h(x)$ for $x\ne0$.

\subsection{Antecedents and scope}
Campana \cite[Conjecture~4.5 and Remark~4.8]{camp:orig} singled out both minimal triples treated below and credited Colliot-Th\'el\`ene with the observation concerning $abc$. The polynomial $abc$ implication is treated by van Schaick \cite[Theorem~1]{d37:vs}, who explains the argument of Smeets and its relation to the work of Abramovich and Elkies. We recall the numerical thresholds in Section~\ref{d37:sec}. Our deduction combines the rational comparison of OpenAI
\cite[Theorem~3.3]{ASH9} with the correspondence between dessins and
Bely\u{\i} maps \cite[Proposition~1.4]{r8:sv}. We use the spectral
theorem and its local pivot lemmas as external results throughout.
Proposition~\ref{prop:gauss} derives the particular estimate
needed for both orientations. The maps enter only through their ramification partitions and four
distinguished inverse images. This lets us work with a split triple
of markings even when the maps themselves have irrational coefficients.

Send the markings to $0,1,\infty$ in the order $k,2,\ell$. Over
$\Q$ write $x=Y/Z$ in lowest terms with $Z>0$. Then
\[
 A=|Y|,\qquad J=|Y-Z|,\qquad C=Z
\]
are pairwise coprime, and one is the sum of the other two.
Conversely, use $Y=-A$ if $J=A+C$ and $Y=A$ otherwise. This
recovers every such triple. At a prime outside the omitted set,
the positive orders on $A,J,C$ must reach $k,2,\ell$ respectively.

The comparison gains a multiple of $\log A$, while the height is
$\log\max(A,C)$. If $C>A$, replacing $x$ by $1/x$ interchanges
the roles of the two thresholds at zero and infinity. This is why
each signature requires two orientations. A height bound yields
finiteness for a fixed set of omitted places. Identifying every
exceptional triple requires a further argument.

\subsection{Main results}
The inequality on the multiplicities is precisely the condition
that the sum of their reciprocals be less than one. We begin with
the two fields in which every embedding selects the same cover.
Both results use \cite[Theorem~3.3 and Lemma~2.4]{ASH9}
through Proposition~\ref{prop:gauss}.

\begin{introtheorem}[Split markings]\label{fronta}
Let $L$ be $\Q$ or a fixed imaginary quadratic field, with three distinct markings in $\mathbb P^1(L)$ and a fixed finite set of omitted places. For integers $3\le k\le \ell$ with
\[
 \frac1k+\frac1\ell<\frac12 ,
\]
the $L$-points outside the markings satisfying the weak conditions of multiplicities $2,k,\ell$ form a finite set.
\proofat{r8:fieldsec}
\end{introtheorem}

The same selection need not work simultaneously at two real
places. Inverting $x$ reverses all signs of $\log|\sigma x|$
at once. The smaller total on the two sides of zero measures the
loss incurred by making a single choice.

\begin{introtheorem}[The cost of opposite archimedean orientations]\label{frontb}
Let $L$ be
a number field of degree at most $B$ and let $x\in L\setminus\{0,1\}$.
For $3\le k\le\ell$ with $1/k+1/\ell<1/2$, impose the thresholds
$k,2,\ell$ at $0,1,\infty$ outside a finite set of places.
Write $R_{\mathcal T}$ for the product of the rational primes below
the omitted finite places and those ramifying in $L$, counting each
prime once. Let $h$ be absolute logarithmic height and put
\[
 u(x)=\min_{\delta\in\{1,-1\}}\frac1{[L:\Q]}
             \sum_{\sigma:L\hookrightarrow\C}(\delta\log|\sigma x|)_+ .
\]
There are absolute gains $s_3,s_4$ given explicitly in
Lemma~\ref{d37:score} and Theorem~\ref{r8:dessin}, respectively.
With $s=s_3$ for $k=3$ and $s=s_4$ for $k\ge4$ we have
\[
 (s-1)h(x)\le s\,u(x)+O_B(1+\log R_{\mathcal T}),\quad
 s>\begin{cases}1.00606& k=3,\\1.0888&k\ge4.\end{cases}
\]
\proofat{r8:fieldsec}
\end{introtheorem}

The markings may also vary. Corollary~\ref{cor:splitmove}
shows that sending a moving split triple to $0,1,\infty$
costs at most a constant times one plus the sum of its three
heights, for bounded field degree. This accounts for both
the change in height and the primes where two markings
have the same reduction. The orientation loss is measured
on the resulting cross-ratio.

\subsection{Choosing the cover}
The following table gives the degree of the map after composition
with the fourth power. The columns distinguish the two orientations according to
which entry realizes $\max(A,C)$. Theorem~\ref{r8:dessin}
and Theorem~\ref{d37:thm} give the corresponding ramification
indices and costs at omitted primes.
\[
\begin{array}{c|cc|c}
\text{minimal signature}& A\ge C & C>A &\text{gain per unit contact}\\ \hline
 (2,4,5)&56&48&s_4>1.0888\\
 (2,3,7)&88&96&s_3>1.00606
\end{array}
\]
For instance, $x=81/32$ gives $A=3^4$, $J=7^2$ and $C=2^5$.
This is an admissible point with no omitted primes for $(2,4,5)$.
The degree-$56$ map measures $\log81$. A gain applied only to
$\log32$ would fall short of the height $\log81$.

Over a number field a single orientation must serve all embeddings.
The quantity $u(x)$ records the smaller of the two archimedean
contributions. If all $|\sigma x|$ are on the same side of one,
it vanishes. This gives Theorem~\ref{fronta} from
Theorem~\ref{frontb}. In mixed cases even a partial saving suffices
when $u(x)/h(x)$ stays strictly below $1-1/s$ by a fixed margin
for points of positive height.

\section{Proof strategy and dependencies}
We sum a comparison over the entire preimage of a parameter.
Four points furnish the positive term, while the ramification
indices of the other points determine the local losses. We then
choose the graph so that every prescribed contact outside the
omitted primes covers these losses.
\begin{center}
\begin{tikzpicture}[font=\small,
 nodestep/.style={draw=black!70,rounded corners=1.4pt,align=center,text width=6.32cm,minimum height=1.04cm,inner sep=3pt},
 main/.style={nodestep,fill=black!5,very thick},
 outer/.style={nodestep,dashed,draw=citeblue},
 arr/.style={-{Stealth[length=1.8mm]},semithick,draw=black!75}]
\node[outer] (s) at (0,0) {OpenAI \cite{ASH9}\\Theorem 3.3 and Lemma 2.4};
\node[nodestep] (a) at (-3.63,-1.85) {Proposition~\ref{prop:gauss}\\Uniform estimate per mark};
\node[nodestep] (b) at (3.63,-1.85) {Local losses at bad primes\\Lemmas~\ref{r8:different} and \ref{r8:bad}};
\node[nodestep] (c) at (0,-3.65) {Height of a complete fibre\\Proposition~\ref{r8:propagate}};
\node[outer] (d) at (0,-5.40) {Dessin correspondence \cite{r8:sv}};
\node[nodestep] (e) at (-3.63,-7.25) {Lemma~\ref{r8:leaves} and Theorem~\ref{r8:dessin}\\Degrees $56,48$};
\node[nodestep] (f) at (3.63,-7.25) {Lemma~\ref{d37:score} and Theorem~\ref{d37:thm}\\Degrees $96,88$};
\node[nodestep] (g) at (0,-9.05) {Rational finiteness \ref{d37:all}\\and control of rational marks};
\node[main] (h) at (0,-10.9) {Theorem~\ref{frontb} via \ref{r8:field}\\Archimedean loss};
\node[main] (i) at (0,-12.75) {Theorem~\ref{fronta} via \ref{r8:imaginary}\\Zero loss in both fields};
\foreach \x/\y in {s/a,a/b,a/c,b/c,d/e,d/f,e/g,f/g,g/h,h/i} \draw[arr] (\x)--(\y);
\draw[arr] (c.west) -- ++(-2.0,0) |- (-5.27,-6.31) -- ([xshift=-1.64cm]e.north);
\draw[arr] (c.east) -- ++(2.0,0) |- (5.27,-6.31) -- ([xshift=1.64cm]f.north);
\end{tikzpicture}
\end{center}
\noindent\small Arrows indicate dependencies. Blue dashes mark external results and heavy borders the principal conclusions.\par\normalsize
For $k=3$ one needs $\ell\ge7$. For larger $k$ the smallest admissible pair in the componentwise order is $(4,5)$. Theorem~\ref{r8:field} controls the loss on passing to other fields.

The comparison in Proposition~\ref{prop:gauss} applies only to
nonrational marks. The last step requires the rational case of
Theorem~\ref{r8:dessin} once more, now to bound a pair of squares
associated with any rational mark in the fibre.

\section{Two dessins for the signature with orders two, four and five}
\label{r8:dsec}

A cover with favourable targets may have a pole of excessive order.
We arrange the other ramification indices first, by a clean dessin on
the sphere. Three simple zeros serve different purposes. Two absorb
the ramification of a fourth power and the third splits into the four
Gaussian targets. This leads to a height bound for $(2,4,5)$, with
any fixed finite set of exceptional primes. The comparison is rational
even though the covers need not be defined over $\Q$.

\subsection{The comparison used in both orientations}
The field generated by the points in a fibre can vary with the parameter. We
therefore need a constant independent of the marked point and
of the field containing it. We derive this uniformity from
\cite[Theorem~3.3, (3.8)]{ASH9} by keeping one mark fixed
throughout the positive support of the order profile.

Let $E/\Q$ be finite Galois. At $v\mid p$ put
$n_v=[E_v:\Q_p]/[E:\Q]$ and use $\nu_v(p)=1$. A rational
flag has a primitive integral row $\alpha_v$, completed by a row
$\beta_v$ to a matrix in $\operatorname{GL}_2(\Z)$. Write
$h_2$ for the height with Euclidean norm at infinity and maximum
norm at each finite place. The flag height is
$S_v=h_2([\alpha_v])=\log\|\alpha_v\|_2$. The weight in our
valuation units is $w_v\ge0$, with finite support. Both the
weight and the flag can be chosen separately at each $v$.

Let $o$ be a nonzero step function of compact support in
$(0,\infty)$, with value $i\in\{1,2\}$ on finitely many disjoint
intervals $[l,h)$ and zero elsewhere. Set
\[
 dR(z)=\frac{dz}{z^2},\quad
 R=\sum i(1/l-1/h),\quad
 \beta_o=\int o(z)\frac{dz}{z},\quad
 \lambda=\frac1R\sum_{i=2}(1/l-1/h).
\]
Let $D_v^0$ be the integrated sum of pivots in
\cite[(2.1)--(2.2)]{ASH9}, before the scalar contact subtraction.
It uses logarithmic valuations $(\log p)\nu_v$ and weight
$w_v\log p$. Thus $D_v^0$ already includes the factor $\log p$.
For the two isolated orders put
\[
 I_1(x;c,d')=\min(x/2,c-x/2),\qquad
 I_2(x;c,d')=\min(x,d',2c-x).
\]

Use the conventions of \cite[Section 2]{ASH9}.
In $W(\mathcal O_{\mathbb C_p^\flat})$ put $\theta_s=\theta\varphi^s$
for Fontaine evaluation after Witt Frobenius, and
$\xi=p-\langle p\rangle$ for a generator of $\ker\theta$.
Brackets denote Teichm\"uller representatives from compatible roots.
For algebraic integral $t$, let $\widetilde t$ be the algebraic lift
modulo $\xi^2$ after inverting $p$, and set
$\partial t=\theta((\widetilde t-\langle t\rangle)/\xi)$.
\begin{prop}[Constant marks and isolated readings]\label{prop:gauss}
For the data above there is a finite
constant $\Phi$ depending only on $o$ such that for each
$P\in\mathbb P^1(E)\setminus\mathbb P^1(\Q)$ one has
\begin{equation}\label{eq:gauss}
 \sum_{p,v\mid p}n_v(\log p)\,\mathcal S_v(P)\le h_2(P)+\Phi,
 \qquad
 \mathcal S_v(P)=\frac{D_v^0}{R\log p}-\frac{w_v S_v}R .
\end{equation}
At a place where $P=[\alpha_v+t\beta_v]$ with
$\nu_v(t)\ge c\ge0$ and $\nu_v(\partial t)\ge d'$,
$d'\le c$, the first coefficient of \cite[Section~2.3]{ASH9}
gives the local bound
\begin{equation}\label{eq:gauss-local}
 \mathcal S_v(P)\ge
 \frac{1}{R}\left(\sum_{[l,h)}\int_l^h
 I_i(w_vz;c,d')\frac{dz}{z^2}-w_v S_v\right).
\end{equation}
\end{prop}

\begin{proof}
Take the identity metric and constant mark $P$ in
\cite[(3.8)]{ASH9}. Nonrationality of $P$ on the whole support
is precisely the hypothesis that allows arbitrary nonnegative
weights. As $\alpha_v$ is primitive integral, $S_v\ge0$ and
$\max(S_v,-\beta_o/2)=S_v$. The height integral is $R h_2(P)$.
Writing
\[
 C_p^0(o)=(\log p)\sum_{j\ge1}\int o(z)o(z/p^j)\,dR(z),
\]
we obtain
\[
 \sum_{p,v\mid p} n_v\left(D_v^0-\tfrac12 C_p^0(o)
                         -w_v(\log p)S_v\right)
 \le R h_2(P)+\tfrac12\big(C_P(o)+D_P(o)\big).
\]
In \cite[(2.3)]{ASH9} each pair of intervals has the same mark,
so $\epsilon_{IJ}=+1$ throughout. Denote this
common expression by $C(o)$. For \cite[(2.4)]{ASH9} an upper
bound is obtained by setting every reflection sign to $+1$,
giving
\[
 D_+(o)=\tfrac14\iint\frac{o(z)o(z')}{z+z'}
             \frac{dz}{z}\frac{dz'}{z'}.
\]
These quantities are finite. In particular the difference kernel
between adjacent intervals has only an integrable corner
singularity, bounded locally by a constant times $1/(x+y)$
in the two distances from their common endpoint. If the support
lies in $[a,b]\subset(0,\infty)$, a nonzero scalar contact
requires $p^j\le b/a$. Since $\sum_{v\mid p}n_v=1$, moving
the full scalar subtraction to the right and dividing by $R$
gives \eqref{eq:gauss} with the single constant
\[
 \Phi=\frac{C(o)+D_+(o)+\sum_p C_p^0(o)}{2R}.
\]

For the lower bound write $z=p^su$ with $1\le u<p$.
At each $u$ separate the slots into singleton groups. The
grouping changes on a finite partition, by compact support
and the finite interval description. Dropping restrictions
from earlier slots enlarges each kernel. Consequently the
joint pivot sum dominates the sum over isolated slots by
\cite[(2.7)]{ASH9}. For a single slot the row
$\alpha_v+t\beta_v$ is primitive at $v$ by unimodularity.
Transport by the $s$th Witt Frobenius takes the two shifts
to $\pm zw_v(\log p)/2$. By \cite[Lemma~2.4]{ASH9} the sum
of the $i$ layers is at least
$(\log p)I_i(zw_v;c,d')$, since all three valuation arguments
in that lemma scale by $\log p$. The bound extends to real
shifts by \cite[Lemma~2.2]{ASH9}. Finally
$p^{-s}dR(u)=dR(z)$, so integration over all slots and division
by $R\log p$ give \eqref{eq:gauss-local} after the flag
charge. The entire scalar term has already entered $\Phi$.
\end{proof}

For later use define the gain at unit contact by
\[
 G(w,S,d')=\frac{\sum\int_l^h I_i(wz;1,d')\,dz/z^2-wS}{R}.
\]
If $w_v=cw$ and the first coefficient has valuation at least
$cd'-u$ with $d'\le1$ and $u\ge0$, homogeneity of the minima
in \eqref{eq:gauss-local} gives
\[
 \mathcal S_v(P)\ge cG(w,S_v,d')-\lambda u.
\]
Indeed only the double intervals can lose anything, and the
minimum drops by at most $u$ there. At zero weight a lower bound
$-D$ on the coefficient valuation gives score at least
$-\lambda D$ for $D\ge0$. In that case we may choose either
axis as the flag so that the coordinate is integral, by dividing
a primitive row by a unit coordinate.

\subsection{First coefficients and local estimates}
At a good prime the ramification index gives a lower bound on the
first coefficient. At an exceptional prime we can instead afford
a loss depending on the degree of the local extension.
For the Witt coefficient defined before Proposition~\ref{prop:gauss}
and $t\ne0$ write $\mathcal L(t)=\partial t/t$, allowing ratios
by multiplicative extension. Brackets of the same nonzero element
differ by a unit with evaluation one. Thus $\mathcal L$ is well-defined
modulo integral errors, and satisfies the logarithmic product rule
there. For integral arguments the ordinary rules for sums and products
hold modulo integral errors by lifting the relation and subtracting the
bracket relation, whose error belongs to $\xi W(\mathcal O_{\mathbb C_p^\flat})$.
This also treats division by units. Unramified integers have integral
first coefficients by differentiating their separable residue equations
and expanding in an integral unramified basis. In a tame field of
ramification index $e$ the bounds for integral $t\ne0$ are
\[
 \nu(\mathcal L(t))\ge-1,\qquad
 \nu(\partial t)\ge\max\{\nu(t)-1,1/e-1\}.
\]
Indeed, after unramified enlargement expand in powers of $p^{1/e}$.
The logarithmic coefficient of this uniformizer has valuation at
least $-1$ since $e$ is a unit. This gives the second lower bound
$1/e-1$ in the expansion. Factoring out the uniformizer power
gives the logarithmic bound and hence $\nu(t)-1$.

We now allow wild ramification at a fixed prime. A bound depending only on the local degree suffices because the exceptional set will be finite.

\begin{lem}[Bounded local degree]\label{r8:different}
Suppose $L/\Q_p$ has degree at most $b$ and ramification index $e$.
For $0\ne t\in\mathcal O_L$ one has
\[
 \nu(\partial t)\ge \nu(t)-1-v_p(e)
 \ge \nu(t)-D_p(b),\qquad D_p(b)=1+\lfloor\log_p b\rfloor .
\]
\end{lem}
\begin{proof}
Let $L_0$ be the maximal unramified subextension. A uniformizer $\pi$
has an Eisenstein equation $P$ of degree $e$ over $L_0$, since its
valuation $1/e$ forces degree at least $e$ and all conjugates have
that valuation. In $P'(\pi)$ the nonzero terms have distinct valuations
modulo $\Z$, with residues $(j-1)/e$ for $1\le j\le e$. Thus
$\nu(P'(\pi))\le v_p(e)+(e-1)/e$. The sum and product rules
modulo integral errors, and integrality of $\partial a$ for
$a\in\mathcal O_{L_0}$, give $P'(\pi)\partial\pi\in\mathcal O_{\C_p}$.
Write $t=\pi^j u$ with $u$ a unit. The expansion of $u$ in the basis
$1,\pi,\ldots,\pi^{e-1}$ has integral coefficients by the distinct
valuation residues of the terms. The product rule gives
$\nu(\partial u)\ge-\nu(P'(\pi))$. Applying the logarithmic rule
to $\mathcal L(t)$ now gives
$\nu(\mathcal L(t))\ge-\nu(P'(\pi))-1/e$, as claimed.
\end{proof}

Let $F$ be a fixed rational function of degree $d$ over a number
field $K$ containing $\iota=\sqrt{-1}$. Assume that $F$ has simple
zeros at $\omega^4=1$. We use the rational flags
$P_\omega=[1-\omega:\iota(1+\omega)]$ and the marked lines $P_U$
obtained by replacing $\omega$ by $U$. The flags are two axes and
two diagonals. Indeed their representatives can be taken to be
$(1,0),(0,1),(1,1),(1,-1)$, of heights $0,0,\log(2)/2,\log(2)/2$.
Use Proposition~\ref{prop:gauss} with a profile of orders one and two and weights
$w_0,w_1$ for which both individual gains at a chosen order $k\ge2$
are positive. Put
\[
 s=2\sum_{j=0}^1G(w_j,j(\log2)/2,1-1/k).
\]
Write $\lambda,\Phi$ for the derivative and scalar costs.
The local score is the normalized pivot integral less the flag
charge, using a primitive row, keeping the scalar contacts on the
global side as in Proposition~\ref{prop:gauss}. In particular a zero weight
and $\nu(\partial t)\ge-D$ give score at least $-\lambda D$.
We use the projective height of the mark on the global side, so
no extra finite row content is counted twice.

\begin{lem}[Cost at a fixed prime]\label{r8:bad}
Take $y\in\Q\setminus\{0,1\}$ with $d$ distinct preimages.
At a place above $p$ let $m=(v_p(y))_+$.
At each of the four rational flags choose a chart with
coordinate $t$ vanishing there, using the two rows of a matrix
in $\operatorname{GL}_2(\Z)$. In each chart represent $F$ by
$P_j(t)/Q_j(t)$ with coprime polynomials scaled to be integral
locally and having at least one unit coefficient between them.
Let $b_p\ge0$ bound all four valuations $\nu(P_j'(0))$ at every
place above $p$. Then the sum of the scores over the fibre
can be taken at least
\[
 sm-(2b_p+2)s-d\lambda D_p(d[K:\Q]).
\]
\end{lem}
\begin{proof}
For zero weight choose an axis for which the corresponding entry of
a locally primitive row is a unit. The ratio of the other entry to it
is integral, including for a point at infinity in the original chart.
Every such coordinate of a point in the fibre lies in an
extension of $\Q_p$ of degree at most $d[K:\Q]$. Thus zero weight
on every branch suffices when $m\le2b_p+2$, by
Lemma~\ref{r8:different}. A coordinate equal to zero has zero
derivative and causes no loss. For larger $m$, the polynomial
$P_j-yQ_j$ has constant term of valuation at least $m$ and linear
coefficient of valuation $\nu(P_j'(0))\le b_p$.
Hensel's lemma at zero gives a point with $\nu(t)\ge m-b_p$.
The four points are distinct because the primitive determinants
between different rational flags are units or have valuation at
most one. Indeed if a single primitive row had contact greater
than one with two flags their mutual determinant would have
valuation greater than one, by completing that row to an integral
basis.

Set $c=m-b_p$. At each chosen point use the corresponding Gaussian
weight multiplied by $c$. The derivative bound $c-D_p(d[K:\Q])$
falls short of $(1-1/k)c$ by at most $D_p(d[K:\Q])$.
The slope bound following Proposition~\ref{prop:gauss} gives
at least $sc-4\lambda D_p(d[K:\Q])$ from the four branches.
The others have zero weight, giving the required bound after
weakening $b_p$ to $2b_p+2$.
\end{proof}

\subsection{A height inequality for an entire fibre}

A simple point over zero contributes the full contact depth.
An unmeasured point with index $e$ needs a base contact of at
least $e$ to avoid a loss. We keep the resulting deficits explicit
so that one bound will serve both orientations.

Suppose now that $F$ is unramified away from $0,1,\infty$ and
$F(\infty)\ne y$. Write $F=P/Q$ with relatively prime polynomials
in $\mathcal O_K[U]$. Enlarge $K$ if necessary to contain the
centres in all three fibres. Fix a finite set $\mathcal B$ of primes
containing $2$, the primes ramified in $K$, those dividing an
index, and those where the homogeneous numerator and denominator
have a common reduction zero or where distinct centres coalesce.
Include any primes needed to make the scalar factors in the
primitive linear factorizations of the three fibres units.
This excludes only finitely many primes by the nonvanishing of
the relevant determinants, scalar factors and resultant.
Outside $\mathcal B$ the local index is preserved at every centre.
There is no additional critical point in the reduction. Indeed the
differential is nonzero by the local unit multiplier at a simple
zero. The prescribed indices already account for the full
$2d-2$ ramification degree of a separable rational map, by the
divisor of its differential.

Write $y=Y/Z$ in lowest terms with $Z>0$, $Y\ne0,Z$, and use
$M=\max(|Y|,Z)$. For a fibre above $a=0,1,\infty$ with index
multiset $E_a$, define
\[
 W_a(j)=\sum_{e\in E_a}(e-j)_++\one_{a=0}(4-4j/k)_+
 \quad(j\ge1),\qquad (x)_+=\max(0,x).
\]
Set $N_0=|Y|,\ N_1=|Y-Z|,\ N_\infty=Z$. Only one of these
integers can be divisible by a given prime.

\begin{prop}[Fibre bound with short orders]\label{r8:propagate}
Impose the geometric conditions of this section, including $F(\infty)\ne y$. Suppose all the marks of this fibre are
nonrational. Then
\begin{equation}\label{r8:propineq}
 s\log |Y| \le \log M + K_F+
 \lambda\sum_{a\in\{0,1,\infty\}}\
 \sum_{\substack{p\mid N_a\\p\notin\mathcal B}}
 W_a(v_p(N_a))\log p.
\end{equation}
One may take, with $n=[K:\Q]$ and coefficient norm $\|\cdot\|_1$,
\begin{align*}
 K_F={}&d(\log 2+|\Phi|)+
 \frac1n\sum_{\sigma:K\hookrightarrow\C}
 \log\big(\|P^\sigma\|_1+\|Q^\sigma\|_1\big)\\
 &+\sum_{p\in\mathcal B}
 \big((2b_p+2)s+d\lambda D_p(dn)\big)\log p .
\end{align*}
\end{prop}
\begin{proof}
At a good prime dividing $N_a$ to order $j$, the local parameter
on the base is $y,1-y$ or $1/y$, according to $a$. In a parameter
$x$ at a centre of index $e$ the map takes the form $x^e u(x)$
with $u(0)$ a unit and $u$ integral in the local ring. After adjoining
an unramified root of $u(0)$, the series $u(x)^{1/e}$ lifts
coefficient by coefficient since $e$ is a unit. The resulting
coordinate change is invertible on the open unit disc. Thus there
are $e$ points there with $\nu(x)=j/e$, all in a tame extension.
A primitive row chart differs from its centre by an element of
valuation at least $j/e$, and the centre is unramified. Its
derivative therefore has valuation at least $\min(0,j/e-1)$,
by the integral sum rule and the tame bound. With weight zero
the total loss at that centre is at most $\lambda(e-j)_+$.
A fibre reducing outside the three branch values has only
unramified lifts by simple-root lifting and costs nothing.

At each of the four marked centres the chart vanishes exactly at
the flag and its multiplier is a unit. Its contact is $j$ and
its derivative has valuation at least $j-1$ by the logarithmic
rule. With weight $jw_i$ the four scores sum to at least
$sj-4\lambda(1-j/k)_+$. The four simple indices make zero
contribution to the first sum in $W_0(j)$. This accounts for
every good-prime term. Apply Lemma~\ref{r8:bad} at the remaining
primes and average with the local degree weights.

For the upper estimate take a common Galois field containing
all the points. Each mark is compared separately over $\Q$ using
Proposition~\ref{prop:gauss}. The weights just chosen have
finite support and the four rational flags admit unimodular
integral completions. All marks are nonrational by hypothesis. The coefficients of $F$ serve only to select
algebraic marks. No comparison over $K$ is used.
The summed upper bound is $\sum_U h_2(P_U)+d\Phi$.

The polynomial $ZP-YQ$ has degree $d$ since $F(\infty)\ne y$.
At every nonarchimedean place its Gauss norm is at most one.
At each archimedean embedding its Mahler measure is at most
$M(\|P^\sigma\|_1+\|Q^\sigma\|_1)$ by the unit-circle bound.
By multiplicativity of the Gauss norm and Jensen's formula,
the local measure $\mathfrak m_v$ of this polynomial with
leading coefficient $a_d$ satisfies
\[
 \log\mathfrak m_v=\log|a_d|_v+\sum_U\log^+|U|_v,
 \qquad
 \sum_v n_v\log\mathfrak m_v=\sum_U h(U).
\]
Here the sum runs over a splitting field with normalized local
degrees, so the term from $a_d$ vanishes by the product formula. The row transformation
has integral entries at finite places, and its Euclidean norm on
$(1,U)$ is at most $2\max(1,|U|)$ at infinity. Thus
$h_2(P_U)\le h(U)+\log2$. Combining the upper and lower estimates
proves \eqref{r8:propineq}.
\end{proof}

\subsection{The two planar graphs}

The preceding estimate puts a specific condition on the three
ramification partitions. In the direction $|Y|\ge Z$, every positive
order outside the exceptional set should cover the corresponding
indices. We construct maps for each choice of the larger higher-order
entry. In the following table, superscripts denote repetitions in a
partition. The subscript on $f$ gives its degree.
\[
\begin{array}{c|ccc}
 &0&1&\infty\\\hline
 f_{14}&4^2,3,1^3 &2^7 & 5^2,4\\
 f_{12}&5,4,1^3 &2^6 & 4^3\\ \midrule
 F_{56}&4^{10},3^4,1^4 &2^{28}&5^8,4^4\\
 F_{48}&5^4,4^6,1^4 &2^{24}&4^{12}
\end{array}
\]

\begin{lem}[Two covers with distinguished leaves]\label{r8:leaves}
There are rational functions over $\overline{\Q}$ unramified away
from the three displayed values and realizing the table, with
$F_{4b}(U)=f_b(U^4)$, $b=14,12$. Both $F_{4b}$ have simple zeros
at the fourth roots of unity. For each cover, at most $2b$ values
$y\in\Q\setminus\{0,1\}$ can have even one rational marked line.
\end{lem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,
 ed/.style={line width=.85pt,draw=citeblue!75!black},
 vv/.style={circle,fill=citeblue!75!black,inner sep=2.65pt},
 lf/.style={circle,fill=urlgreen,inner sep=2.5pt},
 wc/.style={circle,fill=white,draw=citeblue!75!black,line width=.8pt,inner sep=2.05pt},
 every label/.style={font=\footnotesize}]
\begin{scope}
\node[font=\small] at (2,3.22) {$f_{14}$ \quad orders $4,2,5$};
\coordinate (X) at (0,0); \coordinate (Y) at (4,0);
\coordinate (Z) at (2,1.85);
\draw[ed] (X)--node[wc]{}(Y)--node[wc]{}(Z)--node[wc]{}cycle;
\draw[ed] (X)..controls (1,-1.95) and (3,-1.95)..node[wc]{}(Y);
\draw[ed] (X)--node[wc]{}(1.52,-.69) node[lf,label=right:$0$]{};
\draw[ed] (Y)--node[wc]{}(2.37,.56) node[lf,label=left:$1$]{};
\draw[ed] (Z)--node[wc]{}(2.95,2.55) node[lf,label=right:$\infty$]{};
\node[vv,label=left:$4$] at (X){};
\node[vv,label=right:$4$] at (Y){};
\node[vv,label=above left:$3$] at (Z){};
\end{scope}
\draw[black!20] (5.3,-1.55)--(5.3,3.4);
\begin{scope}[xshift=7cm]
\node[font=\small] at (2,3.22) {$f_{12}$ \quad orders $5,2,4$};
\coordinate (X) at (0,.45); \coordinate (Y) at (4,.45);
\draw[ed] (X)..controls (1,2.7) and (3,2.7)..node[wc]{}(Y);
\draw[ed] (X)--node[wc]{}(Y);
\draw[ed] (X)..controls (1,-1.8) and (3,-1.8)..node[wc]{}(Y);
\draw[ed] (X)--node[wc]{}(1.55,1.18) node[lf,label=right:$0$]{};
\draw[ed] (Y)--node[wc]{}(2.45,-.35) node[lf,label=left:$\infty$]{};
\draw[ed] (X)--node[wc]{}(-.57,-.86) node[lf,label=below:$1$]{};
\node[vv,label=left:$5$] at (X){};
\node[vv,label=right:$4$] at (Y){};
\end{scope}
\end{tikzpicture}
\caption{Clean dessins for Lemma~\ref{r8:leaves}. Blue vertices
carry their valencies. Green leaves carry their chosen source
coordinates. White vertices above the value one bisect the edges.
Every face includes the outer boundary where appropriate.}
\label{r8:dessfig}
\end{figure}

\begin{proof}
We use the correspondence between connected dessins and Bely\u{\i}
maps over $\overline{\Q}$ in \cite[Proposition~1.4]{r8:sv}.
The vertex colours give the preimages of zero and one, with
indices their valencies. A face has index half its boundary length,
counting a bridge on both sides. This last rule follows by
following the oriented boundary for a complete turn about the pole,
with two alternating edges for each turn of the image.
The sphere gives a genus-zero source and hence a projective line
over $\overline{\Q}$.

For the first dessin start with a triangle, double its bottom
edge, and insert one leaf into each face. Attach the leaf in the
bigon to the left endpoint, that in the bounded triangle to the
right endpoint, and the exterior leaf to the top vertex.
Before subdivision the vertices have degrees $4,4,3,1,1,1$.
The face lengths are $2+2,3+2,3+2$. Place a white vertex
on each of the seven edges. This doubles the boundary lengths
and gives the first row. For the second dessin take two vertices
joined by three parallel edges on the sphere. Give each of the
three faces one additional leaf, two attached to the left vertex
and one to the right. The degrees are $5,4,1,1,1$, the three
face lengths are all four, and subdivision adds six white vertices.
These are precisely the two embeddings in Figure~\ref{r8:dessfig}.

Choose the coordinate $t$ on each source so that the three leaves
are $0,1,\infty$ as drawn. In both drawings the vertices at the
other ends of the two leaf edges for $0$ and $\infty$, after
suppressing the white vertices, have unequal valencies.
Composing with $t=U^4$ multiplies the two corresponding simple
indices by four and lifts every other centre four times without
ramification. This gives the last two rows of the table.

Suppose $P_U$ is rational. The displayed Gaussian row is invertible
as a projective change of coordinate. Conjugation of its value
is the value at $1/\overline U$, whence $|U|=1$.
Consequently $t=U^4$ satisfies
\[
 f_b(t)=\overline{f_b}(1/t),
\]
where the bar on a function conjugates its coefficients. Indeed
$f_b(t)=y$ is real. The two rational functions cannot coincide.
An identity would make $t\mapsto1/\overline t$ an automorphism
of the embedded coloured graph, because the segment $[0,1]$
is real. It would exchange the leaves at zero and infinity,
contradicting the unequal valencies just observed. Cross
multiplication therefore gives a nonzero homogeneous form of
degree $2b$. Its roots supply at most $2b$ possible image values.
\end{proof}

\subsection{Finiteness and the cost of omitting primes}

For a finite set of rational primes $S$, let $R_S=\prod_{p\in S}p$.
We impose the multiplicity conditions only at primes outside $S$.
The following bounds keep the dependence on $S$ uniform. They
apply even if the powers of the primes in $S$ are unrestricted.

\begin{thm}[The rational model of $(2,4,5)$]\label{r8:dessin}
Let $A,C$ be coprime positive integers
and let $J=A+C$ or $J=|A-C|>0$. Outside $S$ suppose the
positive prime orders of $A,J,C$ are respectively at least $4,2,5$.
There is a constant $\kappa$ independent of $A,C,J,S$ such that
\[
 (s_4-1)\log\max(A,C)
 \le \kappa+\lambda
 \begin{cases}
 44\log R_S & A\ge C,\\
 37\log R_S & C>A.
 \end{cases}
\]
Here $s_4=2\sum_{j=0}^1G(w_j,j(\log 2)/2,3/4)>1.0888$
and $\lambda$ is the normalized mass of the double band. The
successive orders are $1,2,1$ on the intervals with endpoints
$1,1.125,2.845,2.999$, with $(w_0,w_1)=(.550,.463)$. In particular the set of primitive weak
sums is finite for every fixed $S$.
\end{thm}
\begin{proof}
Choose $|Y|=\max(A,C)$ and $Z=\min(A,C)$, taking $Y$ negative
for the sum and positive for a difference. Thus $|Y-Z|=J$.
The two maps have $F(\infty)=0$. Their fibres at $Y/Z$
consist of distinct finite points because $Y/Z$ is not a branch
value. For now exclude the finite set of parameters with rational
marks found directly in Lemma~\ref{r8:leaves}.
Take $k=4$ in Proposition~\ref{r8:propagate} in both directions,
with the stated weights. On a single band $I_1$ changes slope
at $1/w$, and on the double band $I_2$ changes slope at
$3/(4w)$ and $5/(4w)$. Split only at interior cuts. On every
resulting interval use
\[
 \int_l^h(az+b)\frac{dz}{z^2}=a\log(h/l)+b(1/l-1/h).
\]
For each logarithm reduce the argument to $x\in[1,2]$ by powers of
two. With $t=(x-1)/(x+1)$ integrate the geometric series to get
\[
 0\le\log x-2\sum_{j=0}^{39}\frac{t^{2j+1}}{2j+1}
 \le\frac{2t^{81}}{81(1-t^2)} .
\]
Applying these rational enclosures also to $\log 2$ gives
\[
 1.0888088609<s_4<1.0888088610.
\]
The numerical value uses the two axis and two diagonal contributions, including the diagonal height charge. For $A\ge C$
use $F_{56}$, and for $C>A$ use $F_{48}$. When $C>A$ the
orders at the zeros are at least five outside $S$ and hence
also meet the fourth-order derivative requirement.

At every good prime outside $S$, all the applicable deficits
$W_a(j)$ vanish by the table. At a good prime in $S$ the
largest possible loss occurs at $j=1$ in one of the three fibres.
For $F_{56}$ the three values $W_0(1),W_1(1),W_\infty(1)$ are
\[
 10\cdot3+4\cdot2+3=41,\qquad 28,\qquad
 8\cdot4+4\cdot3=44 .
\]
For $F_{48}$ they are $4\cdot4+6\cdot3+3=37$, $24$, $36$.
Apply \eqref{r8:propineq} and take the larger of the two constants
$K_F$. To cover the exceptional parameters of Lemma~\ref{r8:leaves}
take its maximum also with $(s_4-1)h(y)$ over the finitely many
rational values obtained there, using the ordinary logarithmic
height $h(Y/Z)=\log\max(|Y|,Z)$. For each such value the reduced
fraction determines $Y,Z$ uniquely. The strict positive coefficient
on the left bounds the two positive integers for fixed $S$.
\end{proof}

For $y=Y/Z$ in lowest terms, the orders at $0,1,\infty$ are
$v_p(Y),v_p(Y-Z),v_p(Z)$ at each prime $p$. Hence the result gives finiteness for the second
three-point signature in Campana's list
\cite[Conjecture~4.5, preprint version]{camp:orig} on the rational
line with its three rational sections $0,1,\infty$. A fixed
ordered triple of distinct rational sections can be sent to these
by a rational projective transformation. After adjoining to $S$
the finitely many primes at which its matrix or inverse fails
to be integral, the transformation preserves the local orders,
since primitive determinants are multiplied by units. The assertion
therefore extends to such triples and to any componentwise larger
multiplicities. This argument gives no assertion for general number
fields. It gives a bound in terms of fixed algebraic maps, with
no numerical evaluation of $K$ here.

\section{The two orientations at multiplicities three and seven}
\label{d37:sec}
The three Gaussian bands used at four lose a small amount at order
three. The loss disappears when every reading has order two.
Branches of index four are still too expensive above the cube-full
entry. We place both extra fourth powers above the seven-full entry
even when measuring the other one.

\begin{lem}[The Gaussian gain at order three]\label{d37:score}
Use the Euclidean metric and the two axes and two diagonals
defined before Lemma~\ref{r8:bad}. Use order two on $[1,3)$ and zero elsewhere.
For simple contacts of depth $m\ge3$ with derivative valuation
at least $m-1$, use weight $.55m$ on each coordinate target and
$.46m$ on each diagonal. The sum of the four normalized isolated gains is at least
$s_3m$, where $s_3>1.00606$.
\end{lem}
\begin{proof}
Set $d=2/3$, $R=4/3$, $u=d/w$ and $v=(2-d)/w$. Both choices
of weight per unit contact have $1<u<v<3$. Since $m-1\ge dm$,
integrate $\min(wz,d,2-wz)$ against $dz/z^2$. The three intervals
cut by $u,v$ contribute $w\log u$, $d(1/u-1/v)$ and
$2(1/v-1/3)-w\log(3/v)$ respectively. Write $\mathcal I(w)$ for this sum.
After target charges the bound per unit contact is
\[
 s_3=\frac2R\big(\mathcal I(.55)+\mathcal I(.46)-.23\log2\big)\in(1.00606,1.00607).
\]
For the enclosure take $t=(x-1)/(x+1)$ at each logarithm and
$2\sum_{j=0}^{19}t^{2j+1}/(2j+1)$ with error at most
$2|t|^{41}/(41(1-t^2))$ by the geometric series.
\end{proof}

The positive margin at order three is small. To retain it we must
prevent a fourth-order index over the cube-full entry. This forces
different choices for the positions of the two ramified leaves.

\begin{thm}[The two orientations at seven]\label{d37:thm}
Fix a finite set $S$ of primes.
For positive pairwise coprime $A,C,J$ with one the sum of
the other two, suppose that every positive order outside $S$
of $A,C,J$ is at least $3,7,2$, respectively. Then
\[
 \max(A,C)\ll\left(\prod_{p\in S}p\right)^{6656}.
\]
The implied constant is absolute. Consequently there are only
finitely many such triples for each fixed $S$.
\end{thm}
\begin{proof}
Begin with a triangle with vertices $V_0,V_1,V_2$ on the sphere,
reading indices modulo three. Double each edge so that the
two triangles are separated by three digons. Inside the digon
joining $V_i$ to $V_{i+1}$ draw a loop based at $V_i$.
The region outside the loop in the digon now has length three.
Insert a pendant edge from $V_i$ to a new vertex $L_i$ inside
the loop. The region there has length three as well, since the
pendant edge occurs twice in its boundary. There are twelve edges,
three vertices of degree seven and three of degree one.
All eight faces are triangles, with lengths counted with repetition.

Subdivide every edge once by a white vertex, keeping the original
vertices black. By \cite[Proposition~1.4]{r8:sv} the corresponding
rational function $f$ over $\overline{\mathbb Q}$ has degree $24$,
with indices
\[
 (7,7,7,1,1,1)\quad\text{over }0,\qquad
 (2^{12})\quad\text{over }1,\qquad (3^8)\quad\text{over }\infty.
\]
Superscripts here denote repetitions. Send $L_0,L_1,L_2$ to
$0,1,\infty$ in the coordinate $t$. Then $f(U^4)$ has indices
at most $7,2,3$ over these three values. The only new ramification
occurs at the simple zeros at $0,\infty$, where the index
becomes four. The points $U^4=1$ are simple zeros.
Use the parameter $\pm C/A$ with sign chosen so that
$|1-(\pm C/A)|=J/A$.

For the reverse orientation delete the pendant edge to $L_2$
and its endpoint before subdivision. This produces a monogon
within the loop based at $V_2$. The degree is now $22$, and the
lists for the new function $g$ are
\[
 (7,7,6,1,1),\qquad (2^{11}),\qquad (3^7,1).
\]
Send $L_0,L_1$ to $0,\infty$ and the simple pole in the monogon
to $1$. In $1/g(U^4)$ the indices over $0,1,\infty$ are now at
most $3,2,7$. Its four simple zeros at $U^4=1$ measure $A$.
Use the parameter $\pm A/C$ with the analogous choice of sign. In this orientation $U=\infty$ is a pole, and in the forward orientation it maps to zero. Thus the degree condition $F(\infty)\ne y$ holds for both maps. The two maps at $(2,4,5)$ also send infinity to zero.

A rational Gaussian mark implies $U\in\mathbb Q(\sqrt{-1})$
and $\overline U=1/U$. With $b=f$ or $g$, rationality of the
parameter thus gives $b(t)=\overline b(1/t)$, where the bar on
the function acts on coefficients. This cannot be an identity.
Otherwise $t\mapsto1/\overline t$ preserves the coloured dessin
and interchanges the leaves at $0,\infty$. After suppressing the
bivalent white vertices, the core vertices are distinguished
from leaves by degree. Erasing loops and pendant edges exhibits
the digon containing each loop. The other side of its parallel
edges contains the third core vertex. Thus a symmetry must
preserve the directed cycle sending the base of a loop to the
other vertex of its digon, namely $V_i\mapsto V_{i+1}$.
Only cyclic permutations do so, and none transposes two leaves.
There are therefore only finitely many exceptional parameters.
Coprimality determines $A,C$ from their absolute value.

Apply Proposition~\ref{r8:propagate} to all $96$ and $88$ marks
respectively, using $k=3$ in that proposition in both cases and
the profile of Lemma~\ref{d37:score}. All terms $W_a$ vanish
at good primes outside $S$, by the displayed index bounds.
For $p\in S$ use $W_a(j)\le W_a(1)$. In order $0,1,\infty$
the numbers of distinct centres are $(18,48,32)$ in the first
map and $(32,44,14)$ in the second. Indeed every centre splits
into four except the two leaves at $0,\infty$, which each give a
single preimage. Subtracting the counts from the degree and adding
$4-4/3$ in the first position gives
\[
 (242/3,48,64),\qquad (176/3,44,74)
\]
for the two triples of values $W_a(1)$. Each prime appears at
most once. Since $\lambda=1/2$, choosing the orientation measuring
$M=\max(A,C)$ gives
\[
 .00606\log M\le O(1)+\frac{121}{3}\sum_{p\in S}\log p.
\]
Here the constant also absorbs the finitely many omitted parameters
independently of $S$. Now $121/(3\cdot.00606)<6656$ and
$J\le A+C$, proving both assertions.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\sffamily\footnotesize, line width=.75pt]
\foreach \side/\titletext in {0/{Measuring $C$},1/{Measuring $A$}}{
 \begin{scope}[shift={({7.1*\side},0)}]
 \node[font=\sffamily\bfseries,text=citeblue] at (0,2.85) {\titletext};
 \foreach \idx in {0,1,2}{
  \begin{scope}[rotate={120*\idx},shift={(0,2)},rotate=240]
   \draw[black!65] (0,0) -- (3.4641,0);
   \draw[black!65] (0,0) .. controls (.53,-1.56) and (2.93,-1.56) .. (3.4641,0);
   \draw[citeblue,fill=citeblue!5] (0,0) .. controls (1.4,-.02) and (1.83,-.1) .. (1.83,-.51)
       .. controls (1.83,-1.03) and (.57,-.82) .. (0,0);
   \ifnum\idx=2
    \ifnum\side=1
      \node[text=linkred] at (1.22,-.46) {$\infty$};
    \else
      \draw[urlgreen,thick] (0,0)--(1.22,-.46);
      \fill[urlgreen] (1.22,-.46) circle (2.5pt);
    \fi
   \else
    \draw[urlgreen,thick] (0,0)--(1.22,-.46);
    \fill[urlgreen] (1.22,-.46) circle (2.5pt);
   \fi
   \fill (0,0) circle (2.5pt);
  \end{scope}
 }
 \node at (0,2.3) {$V_0$};
 \node at (-2.05,-1.1) {$V_1$};
 \node at (2.05,-1.1) {$V_2$};
 \node[text=black!75] at (0,-2.86) {\ifnum\side=0 Degree $24\to96$\else Degree $22\to88$\fi};
 \end{scope}
}
\end{tikzpicture}
\caption{The two sphere graphs before subdivision. The loop at each
vertex sits in the digon directed toward the next vertex. Removing
one green edge produces the simple pole of $g$ in the right panel.
Degrees are shown before and after substitution of $U^4$.}
\label{d37:fig}
\end{figure}

Increasing either prescribed order only shrinks the set of points.
This monotonicity turns the two computations into a statement
covering the entire range of hyperbolic triples with one order two.

\begin{cor}[Hyperbolic triples with first entry two]\label{d37:all}
Fix a finite set of exceptional primes $S$ and integers $3\le k\le\ell$.
If $1/k+1/\ell<1/2$, the primitive weak sums over $\mathbb Q$
of signature $(2,k,\ell)$ outside $S$ form a finite set.
\end{cor}
\begin{proof}
If $k=3$ one has $\ell\ge7$, so Theorem~\ref{d37:thm}
applies. Otherwise $k\ge4$ and $\ell\ge5$, and the preceding
two-orientation argument at four and five applies by inclusion.
\end{proof}

Campana's Remark~4.8 in \cite{camp:orig} already relates the
three-point question to $abc$. In the setting of van Schaick
\cite[Theorem~1]{d37:vs}, the identity map gives $q=41/42$ at
$(2,3,7)$ and $q=19/20$ at $(2,4,5)$, so suitable polynomial
$abc$ hypotheses also suffice. Indeed in this rational model,
writing $M=\max(A,C,J)$, the radical is bounded by
$M^q\prod_{p\in S}p$. An estimate $M\ll_R\operatorname{rad}(ACJ)^R$
with $Rq<1$ would give the conclusion directly. The argument above
exhibits specific ramification patterns and uses the rational
spectral comparison. It yields finiteness in this model, leaving
the enumeration and the general number-field problem separate.

\section{Number fields with one dominant orientation}\label{r8:fieldsec}

The field of a rational function used to select the marks is
independent of the field of the parameter. The finite-place
estimates therefore extend to algebraic parameters of bounded
degree. Two points need attention. An algebraic parameter can
have conjugates on both sides of the unit circle, and a rational
mark can now occur without giving a real parameter. We address
these separately.

For $x\in L\setminus\{0,1\}$ in a number field $L$, use the
three local orders
\[
 j_0=(\operatorname{ord}_{\mathfrak p}x)_+,\quad
 j_1=(\operatorname{ord}_{\mathfrak p}(1-x))_+,\quad
 j_\infty=(-\operatorname{ord}_{\mathfrak p}x)_+
\]
at each finite prime of $L$, with integral normalization.
At most one is positive. Write $h(x)$ for the absolute
logarithmic height and set
\[
 L_\pm(x)=\frac{1}{[L:\Q]}\sum_{\sigma:L\hookrightarrow\C}
          (\pm\log|\sigma x|)_+,\qquad
 u(x)=\min\{L_+(x),L_-(x)\}.
\]
Let $\mathcal T$ consist of the rational primes below the omitted
places and all rational primes ramifying in $L$. Write
$R_{\mathcal T}=\prod_{p\in\mathcal T}p$.

\begin{thm}[A bound with archimedean loss]\label{r8:field}
Let $[L:\Q]\le B$.
Outside the omitted places require the positive local orders at
$0,1,\infty$ to be at least $k,2,\ell$, where $3\le k\le\ell$
and $1/k+1/\ell<1/2$. Put $s=s_4$ of Theorem~\ref{r8:dessin}
when $k\ge4$, and put $s=s_3$ of Lemma~\ref{d37:score} when $k=3$.
Then
\[
 (s-1)h(x)\ \le\ s\,u(x)+O_B(1+\log R_{\mathcal T}).
\]
In particular the points with $u(x)\le(1-1/s-\epsilon)h(x)$
are finite for any fixed $\epsilon>0$, bounded degree and fixed
$\mathcal T$.
\end{thm}
\begin{proof}
Take $y=x$ or $1/x$ so that $L_-(y)=u(x)$. Inversion interchanges
the orders at $0,\infty$ and preserves the order at one, as follows
from $1-1/x=(x-1)/x$ and the three valuation cases.
Choose the map $F$ for that orientation from the applicable theorem.
Write $K$ for its fixed coefficient and centre field, as in
Proposition~\ref{r8:propagate}, and $n=[K:\Q]$. Only four maps
are needed for all $(k,\ell)$.

\smallskip\noindent\emph{Nonrational marks.}
Suppose first that no mark is rational. In a common Galois field
use the local degrees $n_v$ and the valuation $\nu_v(p)=1$.
By the product formula
\[
 \sum_{p,v\mid p} n_v(\nu_v y)_+\log p
 =h(y)-L_-(y)=h(x)-u(x).
\]
At $p\notin\mathcal T\cup\mathcal B$ the parameter lies locally
in an unramified extension. Its positive local orders in the
normalization $\nu_v$ equal the required integral orders. The
power-series calculation of Proposition~\ref{r8:propagate} takes
place over an unramified extension and all the deficits vanish.

At the remaining primes one may use Lemma~\ref{r8:bad} with
$D_p(dnB)$ and $m=(\nu_v y)_+$. Indeed adjoining $y$ multiplies
the local degree by at most $B$, and the Hensel argument only
compares valuations, allowing fractional $m$. At primes outside
$\mathcal B$ the four derivative bounds $b_p$ may be taken
zero, since each measured centre is simple with good reduction.
Thus the total error is $O_B(1+\log R_{\mathcal T})$,
using $D_p(dnB)\le1+\log_2(dnB)$.

In the global estimate replace $ZP-YQ$ by $P-yQ$.
At a finite place its Gauss norm is at most $\max(1,|y|_v)$,
with the normalized absolute value $|p|_v=p^{-1}$. At an
archimedean embedding the bound for the Mahler measure is
$\max(1,|\sigma y|)(\|P^\sigma\|_1+\|Q^\sigma\|_1)$.
Consequently the same summation over the fibre gives the upper
bound $h(y)+O(1)$. The comparison is still made over $\Q$ at
each individual algebraic mark. Combining with the measured
finite height gives
\[
 s\big(h(x)-u(x)\big)\le h(x)+O_B(1+\log R_{\mathcal T}),
\]
which is the claimed bound after collecting the height terms.

\smallskip\noindent\emph{A rational mark.}
Suppose $P_U=[a:b]$ with coprime rational integers $a,b$.
The four linear forms $a,b,a-b,a+b$ are nonzero because their
vanishing would give a point over zero. At an odd prime outside
$\mathcal T\cup\mathcal B$ dividing one such form, the primitive
pair reduces to the corresponding axis or diagonal.
Indeed, writing $\iota^2=-1$ and $D=b+\iota a$, inversion
gives $U=(b-\iota a)/D$ and
\[
 D(U-1)=-2\iota a,\quad D(U+1)=2b,\quad
 D(U-\iota)=(1-\iota)(b+a),\quad
 D(U+\iota)=(1+\iota)(b-a).
\]
Here $D$ is a unit at every place over this prime. Otherwise,
vanishing of the indicated form modulo the place would force
$a,b$ both to vanish there, since $2$ and $1\pm\iota$ are
units. This also treats primes inert in $\Q(\iota)$.
Each fourth root of unity is a simple zero of $F$ and is
separated from the other centres at a good prime.
The local unit factorization therefore identifies $\nu_v(y)$
with the ordinary prime order of the corresponding integer
form. Since $L$ is unramified here, the contact condition
gives order at least three in either orientation.
In particular $a^2,b^2$ are six-full outside
$\mathcal T\cup\mathcal B$, and
$|a^2-b^2|=|(a-b)(a+b)|$ is powerful there.

Apply Theorem~\ref{r8:dessin} with
$A=a^2$, $C=b^2$ and $S=\mathcal T\cup\mathcal B$.
The two squares are positive, distinct and coprime. At the
rational stage the exceptions were bounded directly by
Lemma~\ref{r8:leaves} for rational parameters. That proof
uses no estimate over a variable field and requires no
rationality of the present parameter $y$.
This gives $\log\max(|a|,|b|)\ll 1+\log R_{\mathcal T}$,
because $\mathcal B$ is fixed. Evaluating the fixed homogeneous
forms for $F$ after the inverse Gaussian transformation gives
$h(y)\le d\log\max(|a|,|b|)+O(1)$. Indeed one can clear the
fixed denominators to make the finite norms at most one and
use the sum of the absolute coefficients at each archimedean
place. This proves the required bound also in the exceptional
case, without any restriction on the number of rational marks.

Finally the stated condition on $u(x)$ leaves $s\epsilon h(x)$
on the left. Bounded height and degree give finiteness since a
primitive minimal polynomial of degree $r$ has Mahler measure
$\exp(rh(x))$ and each coefficient has absolute value at most
$2^r$ times that measure, by expansion in the roots.
\end{proof}

Theorem~\ref{frontb} is precisely the inequality of
Theorem~\ref{r8:field} with the gains specified there.

Over an imaginary quadratic field, complex conjugation preserves
the two absolute values. The loss term therefore disappears even
when the point itself is nonrational.

\begin{cor}[Imaginary quadratic fields]\label{r8:imaginary}
Fix an imaginary
quadratic field $L$, three distinct $L$-rational markings and a
finite set of omitted places. Only finitely many $L$-points meet
the weak conditions for each hyperbolic signature $(2,k,\ell)$.
\end{cor}
\begin{proof}
Send the three distinct field-rational markings to $0,1,\infty$.
Enlarge the omitted set by the primes of nonintegrality of the
chosen transformation or its inverse. At every other prime
primitive determinants retain their orders. The two embeddings
are complex conjugate, so their absolute values agree on $x$
and $u(x)=0$. Apply Theorem~\ref{r8:field} with
$\epsilon=(1-1/s)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fronta}]
Corollary~\ref{r8:imaginary} treats imaginary quadratic fields.
Over $\Q$ the same change of coordinates adds only finitely
many bad primes. In the normalized coordinates
Corollary~\ref{d37:all} gives finiteness, and the coordinate
change is invertible.
\end{proof}

The bound allows a quantitative archimedean loss for fields of
higher degree. It leaves open configurations where both $L_+(x)$
and $L_-(x)$ occupy a substantial fraction of $h(x)$.

\subsection{An example of the archimedean loss}
To see why a common orientation matters, consider a real quadratic unit.
For $x=(3+\sqrt5)/2$, the other embedding gives $x^{-1}$ and $x$ is a unit. Moreover $1-x$ has norm $-1$. Every finite contact is zero in the indicated model. Here
\[
 L_+(x)=L_-(x)=\tfrac12\log x=h(x).
\]
Thus a point satisfying all three contact conditions can lose
the entire height in Theorem~\ref{frontb}.

\subsection{Moving exceptional sets and a norm criterion}
The proof gives a uniform consequence when the omitted primes
vary with the point. In normalized three-point coordinates
let $D(x)$ be the product of rational primes below a finite
place where one of the three contacts is positive but too small.
Include in this product all primes ramified in $\Q(x)$, counting
each prime just once.

\begin{cor}\label{cor:moving}
Fix a degree bound $B$, a signature as in Theorem~\ref{r8:field} and $\epsilon>0$. In any family
of points of degree at most $B$ satisfying
\[
 u(x)\le(1-1/s-\epsilon)h(x),\qquad
 \log D(x)=o(h(x))\quad\text{as }h(x)\to\infty,
\]
only finitely many points occur. In fact write
$(x)=\mathfrak a/\mathfrak b$ with coprime integral ideals in
$L=\Q(x)$ and let $\mathrm N$ be the absolute ideal norm.
The first condition is equivalent to
\[
 \frac{\log\max(\mathrm N\mathfrak a,\mathrm N\mathfrak b)}{[L:\Q]}
 \ge (1/s+\epsilon)h(x).
\]
For algebraic integers
$x\ne0,1$ the first condition is equivalent to
\[
 \frac{\log |N_{\Q(x)/\Q}x|}{[\Q(x):\Q]}
       \ge (1/s+\epsilon)h(x).
\]
\end{cor}
\begin{proof}
Apply Theorem~\ref{r8:field} in the field generated by each
point, omitting just the defective places. Its constant depends
only on the degree bound for the fixed maps. Hence
$s\epsilon h(x)\le C_B(1+\log D(x))$. Along an unbounded
sequence division by the height is a contradiction. Points of
bounded degree and height are finite by the coefficient argument
above. To check the norm criterion, separate the finite contributions
to $h(x)$ and $h(1/x)$. They give the identities
\[
 h(x)-L_+(x)=\frac{\log\mathrm N\mathfrak b}{[L:\Q]},
 \qquad
 h(x)-L_-(x)=\frac{\log\mathrm N\mathfrak a}{[L:\Q]}.
\]
Taking the larger expression gives $h(x)-u(x)$ and hence the
equivalence. If $x$ is integral the denominator ideal is the unit
ideal and $\mathrm N\mathfrak a=|N_{L/\Q}x|$.
\end{proof}
For instance, in a fixed field an integral point all of whose
conjugates have absolute value at least one has $u(x)=0$.
This also covers fields with several archimedean places.

\subsection{Allowing the three markings to vary}
A change of coordinates can affect the local orders where
two markings meet. The heights of those markings control the
total cost of discarding such primes, even when the field and
the change of coordinates vary together.

\begin{cor}[Moving split markings]\label{cor:splitmove}
Fix $B$ and multiplicities as in Theorem~\ref{r8:field}.
Let $P_0,P_1,P_\infty,P$ be four distinct points of
$\mathbb P^1(L)$, with $[L:\Q]\le B$. Impose the weak
conditions on $P$ at $P_0,P_1,P_\infty$ with multiplicities
$k,2,\ell$, respectively, outside the omitted places.
Keep $\mathcal T,R_{\mathcal T}$ and $s$ of that theorem.
For homogeneous representatives write $[U,V]$ for their
determinant and set
\[
 H=h(P_0)+h(P_1)+h(P_\infty),\qquad
 x=\frac{[P,P_0][P_1,P_\infty]}{[P,P_\infty][P_1,P_0]}.
\]
Here $h$ is the projective height, agreeing with the
affine height above and satisfying $h(\infty)=0$. Then
\[
 (s-1)h(P)\le s\,u(x)+O_B(1+H+\log R_{\mathcal T}).
\]
For fixed $\epsilon>0$, only finitely many distinct $P$
occur in a family satisfying
\[
 H+\log R_{\mathcal T}=o(h(P))\quad\text{as }h(P)\to\infty,
 \qquad u(x)\le(1-1/s-\epsilon)h(x).
\]
\end{cor}
\begin{proof}
Use the maximum coordinate norm $\|\,\cdot\,\|$ at every
place. For distinct points $U,V$ and any representatives,
the product formula for $[U,V]$ gives
\[
 \sum_{p,v\mid p}n_v\log
 \frac{\|U\|_v\|V\|_v}{|[U,V]|_v}
 \le h(U)+h(V)+\log 2 .
\]
Indeed the projective height is the weighted sum of log norms,
and each archimedean determinant is bounded by twice the
product of norms. The finite summands are nonnegative.
If the two reductions coincide at $v\mid p$, choose locally
primitive coordinates. The corresponding summand is at least
$n_v\log p/v(p)\ge(\log p)/B$.

Let $\mathcal C$ contain exactly the rational primes below a
collision of two of the three markings. Summing over the
three pairs gives
\[
 \log R_{\mathcal C}\le B(2H+3\log 2).
\]
The projective map sending the markings to $0,1,\infty$ is
represented on a variable column $Z$ by
\[
 MZ=\begin{pmatrix}
 [Z,P_0][P_1,P_\infty]\\
 [Z,P_\infty][P_1,P_0]
 \end{pmatrix}.
\]
With locally primitive representatives its determinant is
$[P_0,P_\infty][P_1,P_\infty][P_1,P_0]$.
Outside $\mathcal C$ this is a unit. The matrix is integral
there and preserves primitive vectors and determinant orders.
Thus $x$ meets the normalized conditions away from
$\mathcal T\cup\mathcal C$.

For the height comparison use fixed global representatives.
Each entry of $M$ is linear in each marking and is a sum of
two signed monomials. The adjugate has the same entry bounds.
For either matrix $N$ we therefore have
\[
 \|NZ\|_v\le c_v\|Z\|_v\prod_{i=0,1,\infty}\|P_i\|_v,
 \qquad c_v=\begin{cases}
 1&v\text{ finite},\\
 4&v\text{ archimedean}.
 \end{cases}
\]
Sum the logarithms first for $M$ and then for its adjugate.
Their composition is scalar, so the product formula yields
$|h(P)-h(x)|\le H+\log 4$.

Apply Theorem~\ref{r8:field} to $x$ with the enlarged set.
Since $\log R_{\mathcal T\cup\mathcal C}\le
\log R_{\mathcal T}+B(2H+3\log 2)$, the height comparison
gives the asserted inequality. Under the two further
conditions the same theorem gives
$s\epsilon h(x)\ll_B 1+H+\log R_{\mathcal T}$.
Along any sequence with $h(P)\to\infty$ we would have
$h(x)/h(P)\to1$, a contradiction. Bounded degree and height
then give finiteness of the points $P$.
\end{proof}

\section{Scope and limitations}
For the quadratic unit $(3+\sqrt5)/2$ the two real embeddings force opposite
orientations. The bound gives no control over points with
$u(x)=h(x)$. For bounded degree and fixed $R_{\mathcal T}$,
Theorem~\ref{r8:field} gives finiteness whenever
$u(x)\le (1-1/s-\epsilon)h(x)$ for a fixed $\epsilon>0$.
Even where this holds, the argument leaves the exact list of
points undetermined.

\section{Code and reproducibility}
The computational material used here is available in the public
repository \cite{campanacode}. Paths are relative to the root of
that repository at the cited revision of the main branch, unless
a different directory or historical revision is specified. Use
the archived versions of the programs, not the most recent
substitute for a specific search. Run all programs with assertions
enabled. No exhaustive search or dessin enumeration is used in the
geometric proofs. The only computational input is the
numerical certificate for the two local gain profiles in
Theorem~\ref{r8:dessin} and Lemma~\ref{d37:score}.
The arithmetic check concerns the strict inequalities $s_3>1$
and $s_4>1$. We reproduced both enclosures with
\href{https://github.com/sapinedamo/weak-campana-sums/blob/a2703f9e534b4ec6e1d1228a04b62e448d6cfd17/paper/series/Reproduction/Progressions/earlier/gains.py}{\nolinkurl{paper/series/Reproduction/Progressions/earlier/gains.py}}.
Run \texttt{python3 gains.py} in that directory and compare the
last two lines with
\href{https://github.com/sapinedamo/weak-campana-sums/blob/a2703f9e534b4ec6e1d1228a04b62e448d6cfd17/paper/series/Reproduction/Progressions/earlier/gains.log}{\nolinkurl{paper/series/Reproduction/Progressions/earlier/gains.log}}.
The script is a standalone Python standard-library program;
no GPU, external data or private software is required. The
functions \texttt{logq} and \texttt{gain} use rational arithmetic
and the logarithm series with forty terms after range reduction.
The outward endpoints, in units of $10^{-10}$, are
\[
\begin{array}{c|rr}
 &\text{lower}&\text{upper}\\ \hline
 s_4&10888088609&10888088610\\
 s_3&10060660871&10060660872
\end{array}
\]
These calculations check the elementary integrals in the two profiles. The proofs derive the ramification partitions
and face lengths directly.

\section*{Provenance}
The spectral input is OpenAI's preprint
\cite[Theorem~3.3, Lemmas~2.2 and~2.4]{ASH9}.
Proposition~\ref{prop:gauss} derives the uniform estimate and
isolated local bounds used here. ChatGPT and Codex assisted with
the analysis, drafting and numerical checks. The spectral theorem
and its applications await independent specialist review.


\begin{thebibliography}{99}
\bibitem{camp:orig} F. Campana, Fibres multiples sur les surfaces.
Aspects g\'eom\'etriques, hyperboliques et arithm\'etiques,
\emph{Manuscripta Math.} \textbf{117} (2005), no.~4.
\href{https://doi.org/10.1007/s00229-005-0570-5}{doi:10.1007/s00229-005-0570-5}. \href{https://arxiv.org/abs/math/0410469}{Preprint version}.

\bibitem{d37:vs} S. van Schaick,
\href{https://arxiv.org/abs/2612.18281}{From polynomial abc to Campana's Orbifold Mordell Conjecture},
preprint, 11 December 2026, arXiv:2612.18281.

\bibitem{ASH9} OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{Absolute spectral height inequalities on the projective line},
OpenAI Math Release, 14 December 2026, revision \texttt{d8a83e95f2}.

\bibitem{r8:sv} J. Sijsling and J. Voight,
On computing Bely\u{\i} maps,
\emph{Publications math\'ematiques de Besan\c{c}on}
(2014), no.~1, 73--131.
\href{https://arxiv.org/abs/1311.2529}{arXiv:1311.2529}.

\bibitem{campanacode} S.~Pineda Montoya,
\emph{Weak Campana sums and powerful neighbours: computational material and verification records},
GitHub repository, 2026,
\href{https://github.com/sapinedamo/weak-campana-sums}{\nolinkurl{sapinedamo/weak-campana-sums}};
\href{https://github.com/sapinedamo/weak-campana-sums/tree/fa1e76192e718d47ae4d81727c3103efd4c4241d}{revision \texttt{fa1e76192e71}} (23 December 2026).

\end{thebibliography}
\end{document}